\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\pdftrailerid{}
\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{Prime-order automorphisms of 53-vertex tournaments with no dominating four-set}{\ResearchAdrian}{Prime-order automorphisms at order 53}{Combinatorics}{Preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert #1\rvert}
\makeatletter
\let\ReadTable\@@input
\makeatother
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\blank}{\text{--}}
\begin{document}
\ResearchOpening
\vspace{-9pt}
{\centering\small\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}\par}
\begin{abstract}
Suppose every four vertices of a tournament on 53 vertices have a common predecessor. We prove that every prime divisor of the order of its automorphism group belongs to \(\{3,5,7,11\}\). The exclusion of a single 53-cycle is known. The main cases are three 17-cycles with two fixed vertices and four 13-cycles with one fixed vertex. We bound incidences between orbits using pairs with exactly eleven common predecessors. Exact finite checks then rule out the remaining arrangements of cyclic blocks, including 46 numerical possibilities at 13. The argument leaves open whether such a tournament exists.
\end{abstract}
\section{The question at order 53}
A permutation of 53 vertices can fix one vertex and rotate four disjoint sets of thirteen simultaneously. Suppose it preserves every edge of a tournament. Can each set of four vertices still have a common predecessor? This action allows six different blocks of edges between moving orbits, each with its own relative positions. There is no requirement that one rotation act transitively on all 53 vertices.

Write \(x\to y\) when \(x\) beats \(y\). A tournament orients each pair in exactly one direction and has no loops. Write \(D(S)\) for the vertices beating every member of \(S\), and use \(D(x,y,\ldots)\) for a list of targets. The property \(S_4\) requires \(D(S)\ne\varnothing\) whenever \(\abs S=4\). A dominating set beats all outside vertices collectively. A four-set is dominating exactly when it has no common predecessor. Since smaller dominating sets can be enlarged, \(S_4\) at this order is equivalent to domination number at least five.

\begin{theorem}\label{thm:main}
If \(T\) is a tournament on 53 vertices with property \(S_4\), then
\(\abs{\operatorname{Aut}(T)}\) has no prime divisor \(p\ge13\).
\end{theorem}

By Cauchy's theorem it suffices to exclude automorphisms of prime order in this range. An involution would interchange two vertices and reverse their edge. Thus only \(3,5,7,11\) can be prime divisors. The trivial group is allowed.

Sch\"utte's function \(f(4)\) is the smallest order, at least four, of an \(S_4\) tournament \cite{E,EP}. The order-52 exclusion \cite{CP} and the quadratic-residue example at 67 \cite{GS} give the reported interval \(53\le f(4)\le67\). An example at a smaller order could be enlarged by adding sinks, as every triple already has a predecessor. Theorem~\ref{thm:main} restricts the symmetries of a possible example at the lower endpoint. It leaves both bounds unchanged.

The proof passes from the permutation to the number of edges between its orbits, then to the edges themselves. The link between these steps is a pair with exactly eleven common predecessors. Such a pair forces many local equalities. In particular two of its predecessors cannot themselves form another such pair. For a cyclic action, this simple observation can forbid several relative positions at once.

\newpage
\section{Known bounds and local equalities}\label{sec:local}
Reid et al.~\cite[p.~166]{R} report Fisher's rotational minimum of 67 for domination number five. At 53 the domination number is at most five. Indeed, a vertex of indegree at most 26 together with a dominating set of its in-neighbourhood dominates the tournament. That neighbourhood can be dominated by at most four vertices by Lemma~\ref{lem:local} below. Direct cyclic computations at 53 also appear in \cite{Canli,Jain}. We repeat this case as a check.

Beltran \cite{B} treats two equal cycles and at most one fixed vertex through order 66. At 53 this would require cycles of even length 26, impossible by taking a power giving an involution. Two prime cycles here leave at least seven fixed vertices. The hardest cases have more cycles still. Deleting a fixed vertex in general can destroy \(S_4\) by removing the only predecessor of a quartet.

Let \(d(x)=\abs{D(x)}\) be the indegree. Call a pair \(P\) \emph{tight} if \(\abs{D(P)}=11\). We recall the local incidence argument in \cite{P,CP,J}. Mukunda \cite[Lemma~6.1 and proof of Lemma~6.2]{M} shows that every member of \(D(P)\) for a tight pair \(P\) has indegree at least 25. This bound also holds for every in-neighbour of a vertex of indegree 23, an observation we use in Lemma~\ref{lem:moving}. Patel's row identity \cite{P} gives both equality conclusions below. Jugosky \cite{J} treats order 53, including an additional global degree bound. We need only the following elementary estimates.

\begin{lemma}\label{lem:local}
In any \(S_4\) tournament of order at least four, triples, pairs and single vertices have at least \(5,11,23\) common predecessors, respectively. If \(P\) is tight and \(R=D(P)\), then
\begin{enumerate}
\item each member of \(R\) beats five members of \(R\) and each outsider beats at most six,
\item distinct \(u,v\in R\) have at least twelve common predecessors, and \(d(u)\ge25\),
\item if \(u\in R\) and \(d(u)=25\), then \(\abs{D(u,v)}=12\) for every other \(v\in R\), and each predecessor of \(u\) outside \(R\) beats six members of \(R\).
\end{enumerate}
\end{lemma}
\begin{proof}
Every set of at most three targets has a predecessor by extension. If \(1\le\abs{D(L)}\le4\) for a triple \(L\), extend \(D(L)\) to a quartet and let \(y\) beat it. Then \(y\notin L\), since every member of \(D(L)\) beats \(L\). The quartet \(L\cup\{y\}\) has no predecessor. Thus \(\abs{D(L)}\ge5\). For any pair \(P\), each \(z\in D(P)\) has at least five predecessors inside \(D(P)\), by adding \(z\) to \(P\). Averaging gives \(\abs{D(P)}\ge11\). Repeating gives \(d(x)\ge23\), hence order at least 47.

At equality for \(P\), the tournament on \(R\) is regular. An endpoint beats none of \(R\). Any other outsider loses to at least five members by the triple bound. For \(u,v\in R\), the nine triples extending them within \(R\) need at least 45 predecessors with multiplicities. Each common predecessor contributes at most four, giving \(\abs{D(u,v)}\ge12\). Summing at \(u\),
\[
120\le\sum_{v\in R\setminus\{u\}}\abs{D(u,v)}
\le5\cdot4+(d(u)-5)\cdot5 .
\]
The five internal predecessors contribute four each and every other one at most five. This proves the degree bound and both equality statements.
\end{proof}

\newpage
\section{Reducing the action}\label{sec:actions}
Assume henceforth that \(T\) satisfies the hypotheses of Theorem~\ref{thm:main}. An automorphism of prime order \(p\ge13\) consists of \(m\ge1\) cycles of length \(p\) and \(f=53-mp\) fixed vertices. Each moving orbit is regular with \(h=(p-1)/2\) wins per vertex by transitivity. Each fixed vertex either beats an entire orbit or loses to it.

\begin{lemma}\label{lem:moving}
Every moving vertex has indegree at least 24.
\end{lemma}
\begin{proof}
If \(d(v)=23\), each member of \(D(v)\) has at least eleven predecessors there. Thus \(D(v)\) is regular. Each member beats some \(z\in D(v)\) and belongs to the predecessor set of the tight pair \(v,z\). All members therefore have global indegree at least 25. But \(h\) of them are in the orbit of \(v\) and have indegree 23.
\end{proof}

The following list accounts for all 18 possibilities, since \(p\le53\) and \(mp\le53\).
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
\(m\)&Primes \(p\)&Reduction\\
\midrule
1&\(13,17,19,23,29,31,37,41,43,47\)&Fixed vertices\\
1&\(53\)&Full cycle\\
2&\(13,17,19,23\)&Fixed vertices\\
3&\(13\)&Fixed vertices\\
3&\(17\)&Two fixed vertices, then cyclic blocks\\
4&\(13\)&One fixed vertex, then cyclic blocks\\
\bottomrule
\end{tabular}
\end{center}

\subsection{One moving orbit}
Let \(A\) be that orbit and first suppose \(f>0\). Write \(X\) for the fixed vertices beating \(A\) and \(t=\abs X\). Since \(h\le23\), Lemma~\ref{lem:moving} gives \(t>0\). For \(x\in X\) and \(a\in A\), the common predecessors of \(x,a\) are precisely the predecessors of \(x\) in \(X\). Hence \(t\ge23\) by averaging. The mean global indegree on \(X\) is at most \((t-1)/2+f-t=f-(t+1)/2\), at most 22 if \(p\ge19\).

For \(p=13,17\) we have \(f\le40\) and \(h\le8\). For every fixed \(y\notin X\), the set \(Z=X\cap D(y)\) has size at least \(11-h>0\) by considering \(D(y,a)\). For \(x\in Z\) the predecessors of \(y,a,x\) are exactly the predecessors of \(x\) in \(Z\), so \(\abs Z\ge11\). Counting edges into \(X\) now gives
\[
 23t\le \binom t2+(40-t)(t-11),
 \qquad t^2-55t+880\le0,
\]
impossible since the discriminant is \(-495\).

If \(f=0\), label the 53 vertices by residues in cycle order. The predecessors of zero choose one residue in each pair \(\{i,-i\}\), \(1\le i\le26\). Those of \(j\) are their translate by \(j\). Every quartet translates to one containing zero. For each of the \(2^{26}=67\,108\,864\) choices, \file{cyclic.cpp} finds a quartet through zero with empty intersection of its four predecessor sets. This reproduces the cyclic exclusion.

\newpage
\subsection{Two moving orbits}
Let \(X,Y\) be the fixed vertices beating \(A,B\), respectively. If \(X\cap Y\ne\varnothing\), each member has at least five predecessors there, by taking it with \(a\in A,b\in B\). The intersection then has at least eleven members. Since both moving orbits lose to it, its mean global indegree is at most \(f-6\le21\), impossible. Thus \(X,Y\) are disjoint.

If both are empty, the moving mean indegree is \((2p-1)/2<23\). Suppose both are nonempty. For \(y\in Y\) and \(x\in X\), all predecessors of \(x,y,a\) lie in \(X\cap D(y)\), since no moving vertex beats both \(x\) and \(y\). This set is nonempty. Taking \(x\) in it shows that its minimum internal indegree is at least five. Each \(y\) therefore has at least eleven predecessors in \(X\), and conversely. This requires
\[
11(\abs X+\abs Y)\le\abs X\abs Y\le(\abs X+\abs Y)^2/4,
\]
whereas \(0<\abs X+\abs Y\le f\le27\).

By symmetry the only remaining case has \(X\ne\varnothing\) and \(Y=\varnothing\). Then \(D(x,b)\) for \(x\in X\) consists of the \(h\) internal predecessors of \(b\) in \(B\). Only \(p=23\) reaches eleven, with equality. Each vertex of \(B\) belongs to such a tight predecessor set, so has indegree at least 25. It beats eleven vertices in \(B\) and all seven fixed vertices, leaving at most \(52-25-11-7=9\) wins in \(A\). But this gives
\[
115\le\sum_{a\in A}\abs{D(x,b,a)}\le11\cdot9=99 .
\]

\subsection{Three or four moving orbits}
\emph{Three 13-cycles.} If a fixed vertex \(x\) beats \(A,B\), it must lose to \(C\) since every outdegree is at most 29. For \(c\in C\), at most six members of \(D(x,c)\) are moving. Choose five fixed members \(y\), each beating \(C\). No vertex of \(A\) or \(B\) beats \(x\), and no vertex of \(C\) beats \(y\). Thus all predecessors of \(x,y\) are fixed, so each \(y\) has at least eleven fixed predecessors. Yet their average fixed indegree is at most \(2+8=10\) since \(x\) loses to all five. Thus each of the fourteen fixed vertices beats at most one orbit. The moving mean indegree is at most \(19+14/3<24\), contrary to Lemma~\ref{lem:moving}.

\emph{Three 17-cycles.} Write \(f_0\to g_0\) for the fixed edge. Each endpoint beats at most one orbit. If both beat \(A\), delete \(g_0\). Every remaining quartet beaten by \(g_0\) lies in \(A\) and is also beaten by \(f_0\). Hence \(S_4\) persists. Add a new fixed sink. Quartets containing it have a predecessor by the triple bound on the remaining tournament. This preserves the action and reduces the common-target case to \(f_0\) beating \(A\) and the new sink beating no orbit. Up to renaming, the ordered targets to test are
\((\blank,\blank),(\blank,A),(A,\blank),(A,B)\), where a dash means none.

\emph{Four 13-cycles.} The single fixed vertex \(F\) beats \(k=0,1,2\) orbits. Name them first in the order \(A,B,C,D\). For \(k=0\) the fixed point is a sink, so its deletion would preserve \(S_4\). We include this case directly to keep the proof independent of the order-52 result.

\newpage
\section{Two quotients with five classes}\label{sec:quotient}
The class sizes \(s\) are \((17,17,17,1,1)\) or \((13,13,13,13,1)\). For classes \(i,j\) define \(w_{ij}\) as the wins in \(j\) of one source in \(i\), and \(b_{ij}\) as the predecessors in \(i\) of one target in \(j\). Transitivity on each class makes both counts constant. Complementing and counting edges in two ways give
\begin{equation}\label{eq:orientation}
 b_{ij}=s_i-w_{ji}-[i=j],\qquad s_j b_{ij}=s_i w_{ij},\qquad d_j=\sum_i b_{ij}.
\end{equation}
Here \(d_j\) is the indegree in class \(j\), and brackets denote an indicator. In a moving block \(b_{ij}=w_{ij}\). For a fixed source beating a 13-cycle, \(w_{ij}=13\) but \(b_{ij}=1\).

\subsection{Mean and tight-pair tests}
Let \(m_j\) be the number of targets in class \(j\), with \(0\le m_j\le s_j\). For each vector of total size two, three or four, count each target set once per common predecessor. Its mean number of predecessors is
\begin{equation}\label{eq:mean}
 \frac{\sum_i s_i\prod_j\binom{w_{ij}}{m_j}}{\prod_j\binom{s_j}{m_j}}.
\end{equation}
This must be at least eleven, five or one, respectively. All comparisons use integer products.

If a pair type with endpoints in classes \(t,u\) has mean below twelve, some pair of that type is tight. Write \(r_i=\abs{R\cap i}\) for the composition of its predecessor set. Enumerate all nonnegative vectors with \(\sum_i r_i=11\), \(r_i\le s_i\). Intersection sizes and Lemma~\ref{lem:local} require
\[
 \max(0,b_{it}+b_{iu}-s_i)\le r_i\le\min(b_{it},b_{iu}),
 \qquad r_i>0\ \Longrightarrow\ d_i\ge25.
\]
There are \(m_i\) endpoints in class \(i\). Counting edges from that class into \(R\) gives
\begin{equation}\label{eq:cap}
 \sum_j b_{ij}r_j\le 5r_i+6(s_i-r_i-m_i)=6(s_i-m_i)-r_i.
\end{equation}
For a singleton in \(R\) equality is required. The same holds for a singleton beating a member of \(R\) of indegree 25. Such a source outside \(R\) cannot be an endpoint. Its edges to every class are known. Allow a separate composition for each forced type, retaining the numerical quotient whenever each has some admissible composition. This relaxation is safe because every realisation supplies all of them.

\subsection{Enumeration at 17}
Write \(AB=w_{AB}\), and similarly for the other moving blocks. A word \((AB,AC,BC)\) determines the moving matrix. Opposite entries sum to 17 and the diagonal is eight. For each fixed pattern \file{quotient.hpp} tries all \(18^3\) words, requiring only \(d_j\ge23\) before the two tests. The last column checks the case already reduced in \S\ref{sec:actions}.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Fixed targets & \(\blank,\blank\)&\(\blank,A\)&\(A,\blank\)&\(A,B\)&\(A,A\) (control)\\
\midrule
Degree &444&558&558&684&678\\
Means &16&16&16&24&16\\
Final &4&4&4&4&12\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\section{Three 17-cycles}\label{sec:17}
For each of the four required patterns, the words left by \S\ref{sec:quotient} are
\[
 (6,11,6),\quad (7,10,7),\quad (10,7,10),\quad (11,6,11).
\]
Exchanging \(A,B\) takes \((a,b,c)\) to \((17-a,c,b)\). We may therefore take
\((17-\ell,\ell,17-\ell)\) for \(\ell=10,11\). The only fact we use about the fixed vertices from now on in this section is that neither beats \(C\).

Label moving vertices by residues modulo 17, increasing by one under the action. Let \(X,Y,Z\) list the \emph{targets in \(C\)} beaten by \(A_0,B_0,C_0\), respectively. The moving predecessors of \(C_i\), in order \(A,B,C\), are
\[
 i-X,\quad i-Y,\quad i-Z,\qquad
 (\abs X,\abs Y,\abs Z)=(\ell,17-\ell,8).
\]
A \emph{skew} set contains exactly one residue from each nonzero opposite pair and omits zero. Thus \(Z\) has \(2^8=256\) choices. The origins of \(A,B\) may be shifted independently. For \(X,Y\) take the least integer mask in each translation class, using bit \(i\) for residue \(i\). A nonempty proper subset of a prime cycle has no nonzero period. This leaves \(\binom{17}\ell/17\) choices for each, namely 1,144 or 728. Keep every \(Z\).

Check the 120 triples \(C_0,C_i,C_j\), \(0<i<j\), and then the sixteen pairs \(C_0,C_i\). Translation covers the others. Only \(\ell=11\) reaches the pair test. For a tight pair with \(q\) endpoints in \(B\) and \(2-q\) in \(C\), \(q=0,1\), write \(u,v,w\) for its predecessor counts in \(A,B,C\). No fixed vertex contributes. The three moving inequalities \eqref{eq:cap} read
\[
\begin{aligned}
 8u+6v+11w &\le102-u,\\
 11u+8v+6w &\le102-v-6q,\\
 6u+11v+8w &\le102-w-6(2-q).
\end{aligned}
\]
Apply these with \(q=0\) to tight \(CC\) pairs. Add a target \(B_0\). Its moving predecessors are a six-set \(U\) in \(A\), a skew set \(H\) in \(B\) and the complement of \(Y\) in \(C\). Include all \(12\,376\cdot256\) choices of \(U,H\), with no further shifts removed. For each \(B_0,C_i\) and each contribution from \(U\), store the \(H\)'s meeting the pair bound and, at equality, the inequalities with \(q=1\). Intersect these lists over all \(i\) for each \(U\). Finally require five common predecessors on all 136 triples \(B_0,C_i,C_j\) with \(i<j\).
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(\ell\)&\(XYZ\)&\(CCC\ge5\)&\(CC\ge11\)&\eqref{eq:cap} on \(CC\)&\(BC\) extensions&\(BCC\ge5\)\\
\midrule
10&335,036,416&0&---&---&---&---\\
11&135,675,904&97,168&85,328&7,616&385,648&0\\
\bottomrule
\end{tabular}
\end{center}
The program \file{seventeen.cpp} also builds all arcs from 51 moving sources to the 18 targets for each of the 385,648 extensions. The minimum on \(BCC\) is \(1,2,3,4\) on \(2\,048,99\,232,282\,000,2\,368\) extensions respectively. At \(\ell=10\) the weaker \(CCC\ge4\) admits 977,664 choices. Neither value of \(\ell\) allows the required minimum of five.

\newpage
\section{Four 13-cycles and the 46 quotients}\label{sec:words}
For each \(k\) generate the \(14^6=7\,529\,536\) words
\[
             (AB,AC,AD,BC,BD,CD).
\]
The moving diagonal is six and opposite entries sum to thirteen. The fixed vertex \(F\) beats just the first \(k\) orbits. Its indegree is at least 26. Require moving indegrees at least 24 by Lemma~\ref{lem:moving}. Keep the lexicographically least word under permutations of the orbits preserving the two sides of the partition given by \(F\). Reordering uses the entire moving matrix, including reverse entries. These are relabellings of the problem, so every example has a representative. Apply \eqref{eq:mean} and the tight-pair tests of \S\ref{sec:quotient}.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(k\)&Degree&Representatives&Means&Final\\
\midrule
0&110,784&4,630&27&4\\
1&155,748&25,972&140&26\\
2&210,948&52,737&51&16\\
\bottomrule
\end{tabular}
\end{center}

\noindent Row \(k.i\) designates the \(i\)-th survivor for \(k\). The generation loops visit \(BC\) before \(AD\), while the word and the lexicographic comparison always place \(AD\) before \(BC\).
\begin{center}
\small
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rcc@{\qquad\qquad}rcc@{}}
\toprule
Row&Word&Test&Row&Word&Test\\
\midrule
\ReadTable words.tex 
\bottomrule
\end{tabular}
\end{center}

\noindent The 19 labels \(TU_q\) specify two orbits and a minimum number of tight offsets (\S\ref{sec:offsets}). A single letter selects a column, \(B^*\) adds equality and \(A+B\) joins two columns (\S\ref{sec:columns}). The 16 labels \(W\) use the predecessors of \(F\) (\S\ref{sec:fixed}). Test selection uses \(k\) and the whole word, independently of row numbers.

\newpage
\section{Cyclic blocks and incompatible offsets}\label{sec:offsets}
Now work in \(G=\Z/13\Z\). Use a column convention throughout the rest of the proof. The mask \(M_{iT}\) lists the \emph{sources in \(i\)} beating \(T_0\). Those beating \(T_j\) are \(M_{iT}+j\). For different moving orbits,
\begin{equation}\label{eq:rev}
 M_{Ti}=\rho(M_{iT}),\qquad \rho(X)=G\setminus(-X).
\end{equation}
Indeed, \(T_s\) beats \(i_0\) exactly when \(i_{-s}\) fails to beat \(T_0\). An internal mask is skew, with 64 choices. The program checks \(\rho^2(X)=X\) on all \(2^{13}\) masks.

Each nonempty proper subset of size \(a\) has a unique translate of index sum zero, since translating by \(j\) adds \(aj\) to the sum. Call this translate normalised. Empty and full masks have just one translate. For a single target orbit the other three origins can be shifted independently. Internal masks are unchanged by shifts of origin. When combining columns we specify exactly which shifts remain free. We never identify masks by multiplying indices by a common unit.

\subsection{The offset test}
In each row marked \(TU_q\), \(F\) cannot beat both orbits. Put \(c_j=\abs{D(T_0,U_j)}\). Counting wins in \(U\) of each predecessor of \(T_0\) gives
\[
 \sum_{j\in G}c_j=\sum_{i=A}^D w_{iT}w_{iU},\qquad
 q=156-\sum_{i=A}^D w_{iT}w_{iU}.
\]
Each \(c_j\ge11\), so at least \(q\) offsets must be tight, since \(13\cdot12=156\). Enumerate the normalised \(x=M_{TU}\) and all skew \(y=M_{TT},z=M_{UU}\). For each \(j\), the common predecessors within the two orbits are
\[
 S_j=y\cap(x+j),\qquad V_j=\rho(x)\cap(z+j).
\]
Call \(j\) eligible if \((\abs{S_j},\abs{V_j})\) occurs in positions \(T,U\) of some composition of eleven among the four moving classes satisfying their four inequalities \eqref{eq:cap}. Every tight offset is eligible.

Suppose \(j\) is tight. For \(s\in S_j,v\in V_j\), Lemma~\ref{lem:local} gives \(\abs{D(T_s,U_v)}\ge12\), hence \(c_{v-s}\ge12\) by translation. Consequently any \(q\) tight offsets form a subset \(J\) of the eligible offsets satisfying
\[
             J\cap(V_j-S_j)=\varnothing\quad\text{for every }j\in J.
\]
This condition includes \(j\) itself. The test in \file{offsets.hpp} enumerates all \(q\)-subsets for each of the \(64^2\binom{13}{w_{TU}}/13\) choices per row. None works in any of the 19 rows.

\emph{Example.} Row 1.15 has \(\sum c_j=35+18+60+36=149\), so \(q=7\). Take
\(x=\{1,2,10\}\), \(y=\{1,2,3,4,5,6\}\), \(z=\{1,2,4,5,7,10\}\). The admissible size pairs are \((0,4),(1,4),(2,4)\). The eligible offsets are \(1,2,6,7,9,10,11\). But \(S_2=\{3,4\}\) and \(V_2=\{4,6,7,9\}\), so \(6-4=2\) forbids 2 itself. Only six candidates remain. Across all 90,112 choices, 4,716 have enough eligible offsets and 744 still do after removing such conflicts. None passes the subset test.

\newpage
\section{One or two columns at a time}\label{sec:columns}
For a column of \(T\), enumerate its skew internal mask and the three normalised external masks of the prescribed sizes. Intersect their translates within each source orbit and add the resulting cardinalities. Count \(F\) once if it beats every target in the set. Translation lets us test sets in \(T\) through \(T_0\) only, giving 12 pairs, 66 triples and 220 quartets.

\subsection{Eight single columns}
For each row marked by a single unstarred letter, the indicated \(T\) beats \(F\). Only the sorted triple of external sizes matters because the three contributions are added. The following counts are successive filters in \file{columns.hpp}. Each initial count is \(64\prod_a(\binom{13}a/13)\) with the three sizes taken with multiplicity.
\begin{center}
\small
\begin{tabular}{@{}crrrrr@{}}
\toprule
Sizes&Rows&Columns&Pairs&Triples&Quartets\\
\midrule
\(4,7,8\)&6&45,999,360&2,473,260&0&0\\
\(6,6,8\)&1&110,398,464&19,805,484&0&0\\
\(6,7,7\)&1&147,197,952&17,537,040&24&0\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Equality in row 1.18}
The \(B\) column has sizes \((5,6,5,9)\) in \(A,B,C,D\) and no fixed predecessor, so \(d_B=25\). Of 34,499,520 columns, 3,351,624 pass the pair test and 25,668 also pass the triple test. For each tight pair \(B_0,B_i\) take the composition \(r\) of its predecessor set \(R\). Every target outside the pair receives at least five edges from \(R\) by the triple bound. The endpoints each receive eleven. Thus, coordinatewise,
\[
       \left(\sum_{s=A}^D r_s w_{sj}\right)_{j=A}^D\ge(65,77,65,65).
\]
Also every pair in \(R\cap B\) has exactly twelve predecessors by Lemma~\ref{lem:local}. The \(B\) column determines all these counts. Among the 25,668 columns the first condition alone retains 96, the second alone retains 2,784 and their intersection is empty.

\subsection{Rows 1.22 and 1.26}
Here \(F\) beats only \(A\). First apply pair and triple tests to the \(A,B\) columns separately. A tight \(AA\) pair includes \(F\) in its predecessor set, so exactly five of its members lie in \(A\) by regularity. Enforce this with the pair test. Use the following moving sizes.
\begin{center}
\small
\begin{tabular}{@{}lcrrr@{}}
\toprule
Column&Sizes&Columns&Pairs&Triples\\
\midrule
\(A\) in 1.22&\(6,7,7,5\)&110,398,464&340,800&2,376\\
\(A\) in 1.26&\(6,7,6,6\)&147,197,952&75,648&80\\
\(B\) in both&\(6,6,9,4\)&25,555,200&3,977,688&112,772\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\subsection{Restoring the relative positions}\label{sec:join}
Fix the \(A\) column, using the origins of \(B,C,D\) to normalise its three external masks. The two columns share one block. By \eqref{eq:rev}, \(M_{AB}=\rho(M_{BA})\). Reversal preserves the index sum modulo 13, since the total residue sum vanishes. The relative shift between \(A\) and \(B\) therefore normalises both directions at once.

In the separately enumerated \(B\) list take every column with exactly that \(M_{AB}\). Keep its internal mask and restore \emph{both} independent translations of \(M_{CB},M_{DB}\). Indeed, once a realisation has its \(A\) column normalised, its \(B\) column differs from an entry of this list by precisely these two possible shifts. Translating one external mask does not affect counts internal to the target orbit. The \(13^2\) placements per matching pair of columns thus include every required possibility.

For each placement test all 13 pairs \(B_0,A_i\) and all 78 triples \(B_0,A_i,A_j\) with \(i<j\). The fixed contribution is zero. The weaker triple test with threshold four is a control.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Row&Matching block&With shifts&\(AB\ge11\)&\(AAB\ge4\)&\(AAB\ge5\)\\
\midrule
1.22&2,469,684&417,376,596&36,527,292&2,461,488&0\\
1.26&100,496&16,983,824&204,336&1,244&0\\
\bottomrule
\end{tabular}
\end{center}
This completes all thirty rows with \(k\le1\).

\section{Two orbits beaten by the fixed vertex}\label{sec:fixed}
For \(k=2\), the predecessors of \(F\) form \(W=U\cup V\), where \(U,V\) rename \(C,D\). For any set \(L\) of one, two or three distinct moving targets we have
\begin{equation}\label{eq:F}
 \abs{D(L)\cap W}=\abs{D(L\cup\{F\})}\ge
 \begin{cases}
 11 & \abs L=1,\\
 5 & \abs L=2,\\
 1 & \abs L=3.
 \end{cases}
\end{equation}
This constrains two new columns before we choose any edges inside \(A\cup B\).

\subsection{The tournament on \texorpdfstring{\(W\)}{W}}
If each \(V\) vertex beats \(a\) members of \(U\), the mean in \eqref{eq:F} for pairs in \(U\) is
\[
  \frac{13\binom62+13\binom a2}{\binom{13}2}
   =\frac{30+a(a-1)}{12}\ge5 .
\]
Thus \(a\ge6\). The reverse valency also has to be at least six. Name the orbits so that \(a=6\). The first column for \(U_0\) combines one of \(\binom{13}6/13=132\) normalised masks in \(V\) and a skew mask in \(U\). Of the \(132\cdot64\) choices, twelve satisfy \eqref{eq:F} on \(U\). For each, the reverse block is determined. Append each of the 64 internal masks of \(V\). Checking the tournament condition and \eqref{eq:F} throughout \(W\) leaves 52 choices. Use all 52 with their labels.

\newpage
\subsection{Extending the same labelled \texorpdfstring{\(W\)}{W} twice}
For \(Q=A,B\) the predecessors of \(Q_0\) in \(W\) have sizes \((l,r)=(b_{UQ},b_{VQ})\) computed from the word. The 16 words yield fourteen different size pairs. Both entries lie between one and twelve and their sum is at least eleven. For each size pair enumerate
\(\binom{13}l\binom{13}r/13\) choices. Normalise only the second mask. Changing the origin of \(Q\) translates both masks together, keeps \(W\) fixed and is independent for \(A,B\). The first mask must therefore run over \emph{all} subsets of its size.

Check \eqref{eq:F} first on \(Q\), then on subsets of \(Q\cup W\) meeting both. In mixed tests one member of \(Q\) may be taken to be \(Q_0\) by translation. For each word take the full Cartesian product of the accepted lists for \(A\) and \(B\) on the very same labelled \(W\). Check \eqref{eq:F} for all \(A_0,B_j\) and their extensions by one other moving vertex in \(W,A,B\). This exhausts the tests involving \(F\). Only five words have nonempty products.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Row&\(W\)'s with both lists&Product sum&Mixed pairs&All of \eqref{eq:F}\\
\midrule
2.2&16&20,436&36&0\\
2.7&16&20,436&36&0\\
2.8&28&3,480&0&0\\
2.11&28&3,480&0&0\\
2.16&52&6,784&6,056&5,908\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Triples with no fixed target}
Each of the 5,908 assignments now determines the \emph{entire} predecessor set of every vertex of \(W\). The tournament on \(W\) is known, \(F\) loses to \(W\), and \eqref{eq:rev} gives all edges from \(A,B\) into \(W\). No choice within \(A\cup B\) can change these sets. The program \file{fixed.hpp} verifies the reversal at every individual edge and computes
\[
  h_W=\min_{\substack{L\subseteq W\\\abs L=3}}\abs{D(L)}
\]
over all 2,600 triples, with sources now allowed anywhere. The distribution is
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(h_W\)&1&2&3&\(\ge4\)\\
\midrule
Assignments&1,952&3,604&352&0\\
\bottomrule
\end{tabular}
\end{center}
For example, write the masks of \(W\) predecessors in order \(U,V\) with bit \(i\) of weight \(2^i\). One surviving assignment before this last test has masks
\[
 \begin{array}{c|cccc}
 \text{Target}&U_0&V_0&A_0&B_0\\ \hline
 \text{Masks}&(2954,622)&(623,5236)&(311,2618)&(237,5237)
 \end{array}
\]
after rechoosing origins. Here \(D(U_0,U_1,U_8)=\{U_9,A_2,B_4\}\). All assignments fall short of the required minimum of five. Alternatively, in row 2.16 alone the \(D\) column has external sizes \(7,7,6\) and no fixed predecessor, so \S\ref{sec:columns} already rules it out on quartets. This finishes the 16 rows and the proof of Theorem~\ref{thm:main}. \hfill\(\square\)

\newpage
\section{Reproducing the finite argument}\label{sec:replay}
An \(S_4\) tournament with the proposed action would pass its assigned test. Counts refer to partial assignments in chosen coordinates, without counting isomorphism classes.

\subsection{Replay}
Use Python 3.9 or later and a C++17 compiler with Clang or GCC population-count builtins. From the source root, run this command offline.\par
\noindent\hspace*{\leftmargini}\file{python3 -B anc/reproduce.py prepare proof}\par
It generates C++ sources from templates, adds the scripts and data, and checks all twenty files. Sort their paths relative to \file{proof} in ASCII order. For each file write its lowercase SHA-256, two spaces, its path using \file{/} and one LF. This ASCII manifest has SHA-256
\begin{center}
\small\file{812013d00cdad6c55c4b2b21c54da856793699f83486ed74be4bb728b92bf77a}
\end{center}
In the new \file{proof} directory, run the following commands with assertions enabled.
\begin{quote}
\file{python3 -B check/run.py}\\
\file{python3 -B relabel.py}\\
\file{python3 -B audit/run.py}
\end{quote}
The first command verifies the inner manifest \file{check/SHA256SUMS}, builds three programs and compares their full outputs byte for byte with the logs. Set \file{CXX} to choose a compiler. For optional undefined-behaviour checks where supported, run
\par\noindent\hspace*{\leftmargini}\texttt{python3 -B check/run.py -\kern0pt-sanitize}\par
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Source & Scope of the associated log\\
\midrule
\file{cyclic.cpp}&Full cycle and controls at 53 and 67\\
\file{seventeen.cpp}&Rotations as in \S\ref{sec:17} and all 256 skew choices\\
\file{small.cpp}&Both quotients, the 46 words and all tests at 13\\
\bottomrule
\end{tabular}
\end{center}
For \(k=0,1\) the program checks list size, uniqueness and membership by full word after generation. For \(k=2\) it derives both sizes for each column. Across \(19+8+1+2+16=46\) rows, each of the three size tests in \S\ref{sec:columns} runs once. At 13 and 17 the explicit predecessor masks fit in 52 and 51 bits respectively. Large counts use 64-bit integers. The cyclic test uses fixed-width bitsets, accepts the nonzero squares at 67 and rejects \(1,\ldots,26\) at 53.

\subsection{Checks on coverage}
The second command reuses the main code. It normalises proper nonempty masks at 13 to index sum one modulo 13, reorders the words and uses greatest rotations at 17. All 46 keys change position. The counts agree by key at 13 and by both distributions at 17.

The third command uses separate implementations. A base-14 scan with ordered target counts recovers all 46 words. At 17 it checks all sixteen ordered fixed choices before renaming. Starting with the block into \(B\), taking greatest rotations and shifting the \(A\) side recovers both rows of \S\ref{sec:join}, including the weaker threshold. Direct set calculations check the examples in \S\ref{sec:offsets} and on \(W\). These checks give no formal verification of the code or shared deductions.

\newpage
\section{Scope of the result}
The multi-cycle obstruction combines local constraints on tight predecessor sets with consistency between translated blocks. Row 1.22 illustrates the role of mixed triples. Millions of relative placements meet the mixed pair bound, but every one fails on a triple. A cyclic search on all 53 vertices imposes different incidences and would not give this test.

The proof is computer-assisted. It uses no classification of tournaments, no general minimum-indegree-24 result at 53 and no computed exclusion at order 52. It gives no answer for the smaller odd primes or for an asymmetric tournament. In particular it neither constructs an \(S_4\) tournament on 53 vertices nor rules out one without the symmetries studied here.

\section*{Contributions and use of AI}
Adrián Castro Puertas selected the question and authorised the investigation. OpenAI Codex developed the mathematical argument, wrote the programs, compared sources and drafted the paper. Separate AI agents checked parts of the argument and implemented further enumerations. ChatGPT Pro reviewed an earlier draft and the same twenty proof files. Independent human mathematical verification is pending.

\end{document}